\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Maximal entanglement without cross penalties},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 81P40, 81P45, 47B10},
  pdfkeywords={self-testing, Bell inequalities, Schmidt coefficients, tilted CHSH}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{cuts}{14}{%
  \textbf{[MISSING VAL: #1]}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{cuts}{fourteen}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[Maximal entanglement without cross penalties]{Maximal entanglement without cross penalties}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/arxiv-1803-05904-a-generalization-of-the-chsh-in-synthesis}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Can a Bell score certify a state even when optimal devices disagree on which pair of answers they used? For projective strategies on arbitrary complex Hilbert spaces, we prove that $L\ge1$ layers of pairs and singletons on $d\ge2$ labels have maximum normalized score $L$. Without cross penalties they certify maximal entanglement exactly when the pair graph is connected. The local isometry error is at most $24d\sqrt{\varepsilon}$ for deficit $\varepsilon$. Coladangelo's layers contain a spanning path. For $d\ge3$ the rate is sharp up to constants at arbitrarily small positive deficits. For $d\ge4$ maximizing tables can differ. For even $d\ge4$, alternating unequal positive amplitudes defeat the printed nonnegative tilt prescription at every nonnegative penalty. On even cycles with $d\ge4$, for arbitrary edge tilts $|u_e|<2$ and penalty at least $1/2$, a simplex optimization determines the unique maximizing table and the robustly certified state. Lean verifies all five of five main statements. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1803-05904-a-generalization-of-the-chsh-in-synthesis}.
\end{abstract}

\maketitle

\section{What the score determines}
A referee asks two devices for labels and scores binary Bell tests on pairs of labels. Coladangelo~\cite{col} asks whether one must penalize answers from different pairs. At zero penalty the optimal score still determines the state, up to local isometries and an auxiliary factor, even though some optimal devices disagree about the pair.

First, we introduce independent signs on the blocks to measure anticommutation errors. Second, we take the square root of Alice's reduced density operator and keep only its diagonal blocks for her common measurement. The eigenvectors of this pinched operator can be chosen with definite labels. We cut its ordered spectrum at positive gaps whose ranks are not divisible by the number of labels. Adjacent labels somewhere in a connected graph must have unequal counts above each such cut. The cost of these imbalances controls the distance from this spectrum to a list of repeated values. We then compare the spectrum with the ordered Schmidt list of the state. Finally, for tilted tests we optimize over the probability simplex to determine consistent ratios.
\section{Scores and results}

A strategy uses a unit vector \(\psi\in\mathcal H_A\otimes\mathcal H_B\) on arbitrary complex Hilbert spaces and projective measurements \((A_x^a)_a,(B_y^b)_b\) (orthogonal projections summing to identity for each question). Answers belong to \(V=\{0,\ldots,d-1\}\), \(d\ge2\). Write
\[
\begin{gathered}
p(a,b|x,y)=\langle\psi,A_x^a\otimes B_y^b\psi\rangle,\\
p_i=\sum_b p(i,b|0,y).
\end{gathered}
\]
All these probabilities form the correlation. A score self-tests a state \(\phi\) if every maximizing strategy admits local isometries into the target spaces tensored with auxiliary spaces, sending \(\psi\) to \(\phi\otimes\xi\) for some auxiliary unit vector \(\xi\), with factors regrouped. Extraction error means the Hilbert norm of the difference under such isometries. Put \(\Phi_d=d^{-1/2}\sum_i|ii\rangle\).

Take any finite number \(L\ge1\) of layers. Each layer \(l=0,\ldots,L-1\) partitions \(V\) into ordered pairs and singletons. Its questions are \(x_0=0,x_1=l+1\) and \(y_s=2l+s\) for \(s=0,1\). For a pair \(e=(i,j)\), let \(s_e=1_{\{i\}}-1_{\{j\}}\) and define
\[
H_e=\sum_{r,s=0}^1(-1)^{rs}\sum_{a,b}s_e(a)s_e(b)p(a,b|x_r,y_s).
\]
For a singleton \(i\), let \(D_i=\tfrac{1}{4}\sum_{r,s=0}^1 p(i,i|x_r,y_s)\).
All sums over blocks count each occurrence in its own layer. Define
\[
G=\sum_e H_e/\sqrt8+\sum_{\text{singletons }i}D_i.
\]
The graph on \(V\) has the pairs as undirected edges.

For Coladangelo's construction~\cite{col} use \(L=1+\mathbf1_{\{d>2\}}\) and pairs
\((2m+l,(2m+l+1)\bmod d)\), \(0\le m<\lfloor d/2\rfloor\).
Unpaired labels are singletons. Then \(G\) is equation (7) of~\cite{col} divided by \(\sqrt8\) at zero penalty. The full paper table also includes the unused questions \(x=2,y=2,3\) when \(d=2\). Both local signs on the second layer use first-label positive, giving the same product as parity. For odd \(d\), equations (5) and (6) of~\cite{col} do not exclude the singleton diagonal from the cross sets. We use no odd-dimensional positive penalty. For each \(0\le k<d-1\), take \(l=k\bmod 2\) and \(m=\lfloor k/2\rfloor\). This gives the edge \((k,k+1)\), hence a spanning path, also when \(d=2\).

\subsection{Zero penalty}

\begin{theorem}\label{main1}
For every collection of valid layers above, the quantum maximum of \(G\) is \(L\). It self-tests \(\Phi_d\) if and only if the graph is connected. For a connected graph every strategy with \(G\ge L-\varepsilon\), \(\varepsilon\ge0\), has extraction error at most \(24d\sqrt\varepsilon\) for suitable isometries and auxiliary vector.
\end{theorem}
\begin{theorem}\label{main2}
For Coladangelo's layers this rate is optimal up to absolute factors. For every \(d\ge3\) there are strategies with arbitrarily small positive deficit \(\varepsilon=L-G\) for which every extraction has error at least \(d\sqrt\varepsilon/(2\sqrt2\,\pi)\).
\end{theorem}
\begin{theorem}\label{main3}
For Coladangelo's layers and every \(d\ge4\), there are two maximizing correlations with different probabilities that the answers belong to different blocks at \((x,y)=(0,0)\), respectively zero and \(1/d\).
\end{theorem}

\subsection{The directed cycle with tilts}

For even \(d\ge4\) use the paper's two layers. Let \(C\) be the sum over their eight question pairs of the probabilities of different blocks. Write
\[
\begin{gathered}
J(u)=\sqrt{8+2u^2},\\
 F=\sum_{e=(i,j)}\frac{H_e+u_e(p_i-p_j)}{J(u_e)}-\delta C.
\end{gathered}
\]
In equation (22) of~\cite{col} the parameters are \(0<c_i<1\), \(\sum c_i^2=1\), \(\delta>0\),
\(t_e=(c_i^2-c_j^2)/(c_i^2+c_j^2)\),
\(u_e=2|t_e|/\sqrt{2-t_e^2}\). Equivalently the nonnegative tilt satisfies
\(\sin(2\arctan(c_j/c_i))=\sqrt{(4-u_e^2)/(4+u_e^2)}\).
The wrap is \((d-1,0)\), including in the marginal term. At \(d=2\) the paper omits the second tilted sum and both cross sets are empty. The following tilted results are restricted to even \(d\ge4\). We also allow the zero-penalty extension and arbitrary real \(|u_e|<2\).

\begin{theorem}\label{main4}
For any common tilt \(u_e=u\) and \(\delta\ge0\), the maximum is \(2\sqrt8/J(u)\). Deficit \(\varepsilon\) permits extraction of \(\Phi_d\) with error at most \(24d\sqrt{J(u)\varepsilon/\sqrt8}\). For alternating printed coefficients proportional to \((1,r,1,r,\ldots,1,r)\), \(0<r<1\), the actual maximum fails to self-test the specified state even at zero penalty.
\end{theorem}
\begin{theorem}\label{main5}
For every tilt list above, compatible or otherwise, and \(\delta\ge1/2\), the true maximum is \(M=\max_z W(z)\) on the probability simplex, where
\[
W(z)=\sum_{e=(i,j)}
 \frac{2\sqrt{(z_i+z_j)^2+4z_i z_j}+u_e(z_i-z_j)}{J(u_e)}.
\]
There is a unique maximizer \(z^*\), strictly positive. The full maximizing correlation is unique. Every quantum maximizer has \(C=0\) and \(p_i=z_i^*\). Even when \(M<2\), the score robustly self-tests \(\sum_i\sqrt{z_i^*}|ii\rangle\) with extraction error at most \(K(d,u)\sqrt{M-F}\) for a finite constant independent of the strategy and of \(\delta\ge1/2\). One has \(M=2\) exactly when \(\prod_e(1-b_e)/(1+b_e)=1\), \(b_e=2u_e/J(u_e)\). Thus for nonuniform printed coefficients \(M<2\). The penalty in this assertion is sufficient, with no claim of optimality.
\end{theorem}

\section{Proofs}
We suppress tensor identities. Subscript \(2\) on operator norms denotes the Hilbert--Schmidt norm.
\subsection{Binary tests that allow mismatches}\label{proof1}

On a pair plane in the label basis write \(Z=\operatorname{diag}(1,-1)\) and let \(X\) swap the labels. On \(\Phi_d\), use the label basis for Alice's common input, \(X\) on each pair for her layer input, and \((Z+(-1)^s X)/\sqrt2\) on each pair for Bob. Positive and negative eigenvalues report the first and second labels. Both parties report a singleton on its line. These orthogonal sums contribute \(2/d\) per pair and \(1/d\) per singleton, with no mismatches. The same construction restricted to a connected component of size \(m\) gives the full layer sums on \(\Phi_m\), with zero projections elsewhere. If \(m<d\) the Schmidt rank precludes extraction of \(\Phi_d\).

For the upper bound and stability, temporarily tensor the strategy with a Bell pair \(\Phi_2\), writing the augmented vector as \(\omega\). In one layer assign independent fair signs to all blocks. On a pair use its sign times the difference of its two answer projections on each question, tensored with qubit identity. On a singleton use its sign times its answer projection tensored with the corresponding ideal binary qubit operator \(Z,X,(Z+X)/\sqrt2,(Z-X)/\sqrt2\) from above. Sum over blocks on each question, obtaining reflections \(A,E,U,V\) in this order. Write \(S=(U+V)/\sqrt2,T=(U-V)/\sqrt2\).

The mean of the normalized binary CHSH score \(\langle AS+ET\rangle_\omega/2\) is the layer score. Different blocks average out, and on the Bell pair each signed CHSH term gives \(1/\sqrt2\) before normalization, yielding the singleton coefficient \(1/4\). Since \(S^2+T^2=2I\) and \(ST+TS=0\), the layer deficit \(\varepsilon_l\) from 1 obeys
\[
\begin{gathered}
\mathbb E(a^2+b^2)=4\varepsilon_l,\\
 a=\|(A-S)\omega\|,\quad b=\|(E-T)\omega\|.
\end{gathered}
\]
Hence each deficit is nonnegative and
\[
\|\{A,E\}\omega\|\le(1+\sqrt2)(a+b).
\]
Indeed \(AE\omega\) is within \(b+\sqrt2a\) of \(TS\omega\) by cross-party commutation, and similarly for \(EA\omega\). Here \(\{R,Q\}=RQ+QR\). We will use only \(\sum_l\varepsilon_l\le\varepsilon\).

\subsection{Spectral cuts and divisibility}\label{proof2}

Let \(D\) be the positive square root of Alice's original reduced density operator and \(D'=D\otimes I_2/\sqrt2\) its augmented counterpart. Then \(\|M\omega\|=\|MD'\|_2\) for any Alice operator. For bounded self-adjoint operators \(M,N\) on opposite sides,
\[
\|[D',M]\|_2^2\le 2\|(M-N)\omega\|^2.                 \tag{1}
\]
In Schmidt bases with coefficients \(d_i\), the two off-diagonal entries for \(i,j\) in the vector difference contribute
\(|d_j m-d_i n|^2+|d_i m-d_j n|^2\), with \(m=M_{ij},n=N_{ji}\), by self-adjointness. Minimizing in \(n\) gives
\((d_i^2-d_j^2)^2|m|^2/(d_i^2+d_j^2)\ge(d_i-d_j)^2|m|^2\)
when the denominator is positive. The commutator counts both orders. Entries leaving Alice's Schmidt support contribute the same bound with one coefficient zero, and terms wholly off support vanish. This proves (1), also for infinite spaces by summing nonnegative terms.

Put \(P_i=A_0^i\), \(D_0=\sum_i P_iDP_i\), \(D_0'=D_0\otimes I_2/\sqrt2\), and \(h=\|D-D_0\|_2=\|D'-D_0'\|_2\). In every layer
\[
2h^2\le\mathbb E\|[D',A]\|_2^2\le8\varepsilon_l.
\]
Indeed for distinct labels the squared difference of their signed qubit factors, in normalized Hilbert--Schmidt norm and expectation, is 2 for different blocks and 4 within a pair. Thus \(Lh^2\le4\varepsilon\).

Define
\[
B=\sum_l\mathbb E\left(\|[D_0',E]\|_2^2+
                  \tfrac{1}{4}\|\{A,E\}D_0'\|_2^2\right).
\]
With \(D'\) instead of \(D_0'\), (1) and Section~\ref{proof1} bound this sum by
\((8+2(1+\sqrt2)^2)\varepsilon\).
Replacing \(D'\) by \(D_0'\) costs at most \(2h\) and \(h\) in the two norms (the latter including the factor \(1/2\)). Squaring with \((x+y)^2\le2x^2+2y^2\) gives
\[
B\le 2(8+2(1+\sqrt2)^2)\varepsilon+10Lh^2\le80\varepsilon. \tag{2}
\]

Let \(s_1\ge s_2\ge\cdots\) be the eigenvalues of \(D_0\), padded with zeros in finite rank, and \(g_k=s_k-s_{k+1}\). We claim that on a connected graph
\[
\sum_{d\nmid k} g_k^2\le2 B.                                  \tag{3}
\]
For each positive gap take the top \(k\) eigenvectors respecting the labels and include both qubit coordinates, giving a cut of dimension \(2k\). For a fixed layer and signs use an eigenbasis of \(D_0'\) diagonalizing \(A\) and respecting labels, possible since its factors are identity or diagonal up to sign. Denote the eigenvalues by \(r_j\) and signs by \(a_j\). Let \(n_i\) count original vectors of label \(i\) above the cut. The excess of plus over minus dimensions there is
\[
2\sum_{e=(i,j)\text{ in layer}}\sigma_e(n_i-n_j).
\]
Singletons give zero. For \(d\nmid k\) the counts cannot all coincide, so in some layer a coefficient is nonzero. Conditional on the other signs, the absolute excess is at least 2 with probability at least half.

For a cut count the squared entries of \(E\) from columns above the cut to rows below it, plus those from columns above to rows above of the \emph{same} sign. This cost dominates the absolute excess. Indeed columns of the majority sign have total squared mass their number by unitarity, and the opposite rows above can absorb at most their number. Therefore each relevant cut has expected cost at least 1 summed over layers.

Multiply each cost by \(g_k^2/2\) and sum over relevant cuts. An entry from column \(j\) to row \(i\) crossing cuts is charged a total weight at most \((r_j-r_i)^2\) for crossings, since augmented gaps are \(g_k/\sqrt2\) and sums of squared gaps are bounded by the squared sum. Its same-sign above-cut charges have total weight at most \(r_j^2\) when \(a_i=a_j\), zero otherwise. These are exactly bounded by the entry weights in the commutator and quarter anticommutator squares in (2). This proves (3) by nonnegative summation. Rows in the kernel of \(D_0'\) have \(r_i=0\) and still count all crossing entries of \(E\). Only positive gaps require cuts.

Group the original \(s_j\) in consecutive packets of \(d\), replacing each packet by its mean, to get a sequence \(w\). In a packet the squared error is at most \(d\) times its squared range, at most \(d^2\) times the sum of its internal squared gaps. Hence \(\|s-w\|_{\ell^2}\le\sqrt{160}\,d\sqrt\varepsilon\). The variance identity
\(\sum (s_j-\bar s)^2=d^{-1}\sum_{i<j}(s_i-s_j)^2\)
improves this by a factor of two in squared error, giving \(\sqrt{80}\,d\sqrt\varepsilon\).
The ordered Schmidt list of the \emph{original} state differs from \(s\) in \(\ell^2\) by at most \(h\). To see this, expand \(\operatorname{Tr}(DD_0)\) in the two eigenbases. Squared overlaps have row and column sums at most one, so the trace is at most the dot product of decreasing eigenvalue lists. Indeed integrate the two positive level-set indicators of the eigenvalues, for which the overlap sum is at most the smaller set size. Expand the squared norm to obtain the assertion.

The list \(w\) is nonzero since \(D\) is positive nonzero and some compression is nonzero. Normalizing it increases its distance from the original unit list by at most a factor of two. Map the original Schmidt bases in order into label and packet coordinates on each side, extending isometrically on complements by enlarging the auxiliary spaces. The normalized repeated list gives \(\Phi_d\otimes\xi\) with auxiliary coefficients \(\sqrt d\) times the normalized packet means. Thus the extraction error is bounded by
\[
2(h+\sqrt{80}\,d\sqrt\varepsilon)\le24d\sqrt\varepsilon.
\]
The doubled cut counted both qubit coordinates. Grouping the original list therefore requires no auxiliary Bell pair at extraction. This proves Theorem~\ref{main1}.

\subsection{Optimal rate and failure of table uniqueness}\label{proof3}

For \(d\ge3\) and \(0<t<1\) use the ideal measurements of Section~\ref{proof1} on a diagonal state with coefficients
\[
q_i=\frac{1+t\cos(2\pi i/d)}{\sqrt{d(1+t^2/2)}}.
\]
The cosine sums to zero and its square sums to \(d/2\) by geometric summation. A pair contributes \((q_i+q_j)^2/2\) by evaluating \((ZZ+XX)/2\), where products here denote tensor products. Singletons contribute their full mass. Therefore
\[
0<\varepsilon=\tfrac{1}{2}\sum_e(q_i-q_j)^2\le2\pi^2t^2/d^2
\]
by connectivity and the Lipschitz bound for cosine including the wrap. Indeed there are at most \(d\) edges, each with difference at most \(2\pi t/(d\sqrt d)\). Thus any prescribed ceiling \(\varepsilon_0>0\) can be met by choosing \(t\) sufficiently small. Any extracted target times auxiliary state has largest Schmidt coefficient at most \(1/\sqrt d\), hence overlap with any product unit vector at most that number. Summing over the input Schmidt terms bounds the absolute overlap after any isometries by \(\sum q_i/\sqrt d=1/\sqrt{1+t^2/2}\). The distance is at least \(t/2\), since \(2(1-1/\sqrt{1+t^2/2})\ge t^2/4\) by rationalization. This proves Theorem~\ref{main2}.

For Theorem~\ref{main3} change only the first two pairs of layer zero on \(\Phi_d\). Choose real orthonormal coordinates \(a,b,c,f\) on those four labels so the first pair of label vectors is \((a\pm b)/\sqrt2\), and the second is \((c\pm f)/\sqrt2\), plus first. Write \(R_{ij}=|i\rangle\langle j|+|j\rangle\langle i|\). The two common-input differences and the new layer-input differences are
\[
\begin{gathered}
Z_1=R_{ab},\quad Z_2=R_{cf},\\ X_1=R_{ac},\quad X_2=-R_{bf}.
\end{gathered}
\]
Bob uses the differences
\[
 U_{j,s}=(Z_j+(-1)^s X_j)/\sqrt2.
\]
These swap respectively \(a\) with \((b+(-1)^sc)/\sqrt2\) and \(f\) with \((c-(-1)^sb)/\sqrt2\), killing the orthogonal complements. Their support planes partition the four coordinates, as do Alice's for each input. Report the two signs on each plane. All matrices are real symmetric, so the expectations are trace products divided by \(d\). Each modified pair contributes \(\operatorname{Tr}(Z_j^2+X_j^2)/(2d)=2/d\). Its same-block probability at input 00 is \(\operatorname{Tr}(Z_j^2 U_{j,0}^2)/d=3/(2d)\). The four coordinates thus lose \(1/d\) to mismatches, with unchanged optimal score.

\subsection{Constant tilt}\label{proof4}

Each vertex occurs once with each marginal sign. Thus constant tilt gives \(F=\sqrt8\,G/J(u)-\delta C\), with equality in the upper bound at the ideal strategy. Theorem~\ref{main4} follows from Theorem~\ref{main1}. Alternating coefficients give constant positive tilt. The ideal rank-\(d\) maximizer cannot extract the specified unequal coefficients, since the auxiliary would have to have rank one and local isometries preserve all Schmidt coefficients.

\subsection{The maximizing distribution for arbitrary tilts}\label{proof5}

We now work on the even cycle, \(d\ge4\). On an edge set \(m=x+y,q=x-y\). The nonlinear numerator in \(W\) is
\[
f(x,y)=2\sqrt{2m^2-q^2}=\min_{|a|\le2}\{J(a)m-aq\}.
\]
For \(m>0\), differentiation gives the unique minimizer
\[
 a=2(q/m)/\sqrt{2-(q/m)^2},
\]
including the two endpoints. The zero case is immediate. Thus \(W\) is concave and continuous, and at most 2 by testing the given tilt. Equality requires \(q=b_em\) on every edge, forcing positivity by propagation and exactly the product criterion in the statement. Indeed one may then propagate the ratios around the cycle and normalize. The sine equation for a nonnegative candidate \(v\) gives \(1-t_e^2=(4-v^2)/(4+v^2)\) on squaring. Hence \(v^2(2-t_e^2)=4t_e^2\), fixing \(v=u_e<2\), and substitution verifies the original identity. Thus the printed branch is nonnegative, so its product is below one for a nonconstant list.

A maximizer exists by compactness. To exclude zeros, take any maximal consecutive run of zeros of a candidate maximizer. Choose a probability vector supported on this run, positive throughout it, with the preferred ratios \((1-b_e)/(1+b_e)\) on all internal edges. This is possible on a path, including a single vertex. Add a small positive multiple of this vector before renormalizing. Internal edges gain exactly their added masses by homogeneity. On either boundary edge the derivative per unit added at its empty end is \((6\pm u_e)/J(u_e)>1\), using \(|u_e|<2\). Hence the directional derivative before normalization exceeds 2, counting each added mass twice. Normalization subtracts only the current value, at most 2. This contradicts maximality. Two different positive maximizers would have different ratios on some edge by connectivity. On that edge the minimizing tilts differ, so the minimum of the linear forms at their midpoint strictly exceeds the average of their two minima. This contradicts maximality again.

For any distribution \(z\), the diagonal state with coefficients \(\sqrt{z_i}\) and Section~\ref{proof1}'s measurements with Bob changed on each plane to
\(\cos\mu\, Z+(-1)^s\sin\mu\,X\)
realizes \(W(z)\). Here \(\mu\) is the principal value
\[
\mu=\arctan\frac{2\sqrt{z_i z_j}}{z_i+z_j}\in[0,\pi/4]
\]
when \(m=z_i+z_j>0\), and \(\mu=0\) on an empty plane. In the first case \(\cos\mu\) and \(\sin\mu\) are \(m\) and \(2\sqrt{z_i z_j}\) divided by \(\sqrt{m^2+4z_i z_j}\), so \(H_e=2m\cos\mu+4\sqrt{z_i z_j}\sin\mu=f(z_i,z_j)\). On an empty plane both sides are zero. Moreover \(C=0\).

Use the minimizing tilt \(a_e\) at \(z^*\) on each edge, and put \(h_e=J(a_e)/J(u_e)\). In particular \(|a_e|<2\). More explicitly, the coefficient of \(z_i\) from an outgoing edge is \((J(a_e)-a_e+u_e)/J(u_e)\). That from an incoming edge uses the opposite sign on both tilts. Moving mass between any two vertices has zero derivative at the maximum. The supporting linear form obtained by freezing these tilts in \(W\) has equal coefficients at all vertices, since it is the differential at the interior optimum. Its value on the simplex is \(M\) by homogeneity. Consequently for \emph{any} strategy
\[
\begin{gathered}
M-F=\delta C+\sum_e h_e\bigg[p_i+p_j\\{}-
                   \frac{H_e+a_e(p_i-p_j)}{J(a_e)}\bigg].
\end{gathered}\tag{4}
\]
The bracket need not be positive on individual edges. We next control its negative part while retaining squared residuals.

\subsection{A weighted bound with residuals}\label{proof6}

On one edge let \(Z,X\) now denote Alice's two partial signs (differences of projections), \(P=Z^2,Q=X^2\). Write \(B_{sb}\) for Bob's projector on that edge at local question \(s\) and sign \(b=\pm1\), and \(T_s=\sum_b B_{sb}\). Put \(a=a_e,J=J(a),w=1/J,\lambda=a/(2J),\mu=w^2-\lambda^2\). For \(z=(-1)^s\) set
\[
\begin{gathered}
Y_s=I/2+z(\lambda X+\mu\{Z,X\}),\\
 R_{sb}=I/2-(\lambda+bw)Z-z(bw-\lambda)X .
\end{gathered}
\]
On a Bob outcome inside the edge, expansion gives
\[
\begin{gathered}
Y_s-\lambda Z-bw(Z+zX)
 =R_{sb}^2\\{}+(\lambda+bw)^2(I-P)+(bw-\lambda)^2(I-Q).
\end{gathered}
\]
Here \(2(w^2+\lambda^2)=1/4\). On an outside outcome
\[
\begin{gathered}
Y_s-\lambda Z\ \ge\ (2I-P-Q)/4+c(P+Q),\\
 c=1/4-|\lambda|-\mu=\tfrac{1}{2}(1/2-|a|/J)^2.
\end{gathered}
\]
This uses \(\pm Z\le P,\pm X\le Q\) and \((Z+zX)^2\ge0\).

Let \(P_0=P,P_1=Q\), and let \(U_{rs}=\langle(I-P_r)T_s\rangle\), \(V_{rs}=\langle P_r(I-T_s)\rangle\), with expectations on \(\psi\). Tensor the inequalities with the respective Bob projections and sum. Since \(Y_0+Y_1=I\), the normalized tilted contribution plus
\(N_e=\sum_{s,b}\|R_{sb} B_{sb}\psi\|^2\)
is at most
\[
\begin{gathered}
1-\tfrac{1}{4}\sum_{r,s}\langle(I-P_r)(I-T_s)\rangle-c\sum_{r,s}V_{rs}
 \\=\langle P\rangle+\sum_s[
 \tfrac{1}{2} U_{0s}-(\tfrac{1}{4}+c)V_{0s}\\{}+(\tfrac{1}{4}-c)V_{1s}].
\end{gathered}\tag{5}
\]
For the equality use \(U_{rs}-V_{rs}=\langle T_s-P_r\rangle\).

In each layer a mismatch appears once as \(U\) on Bob's edge and once as \(V\) on Alice's edge. Since \(h_e\le\sqrt2\), a row-1 mismatch has weighted coefficient at most \(\sqrt2/4\). For row 0 note
\[
\begin{gathered}
h_e(1/4+c)\ge\tfrac{1}{4} J(1/4+c)
 \\=\frac{3-2t+t^2}{8\sqrt{2-t^2}}>5/24,\quad t=2|a|/J .
\end{gathered}
\]
Indeed \(\sqrt{2-t^2}\le57/40-2t^2/5\) by the arithmetic-geometric mean inequality with comparison value \(5/4\), and
\(3(3-2t+t^2)-5(57/40-2t^2/5)=5(t-3/5)^2+3/40\).
The row-0 coefficient is at most \(\sqrt2/2-5/24<1/2\) (square \(\sqrt2/2<17/24\)). Equations (4)--(5) give
\[
M-F\ge \kappa C+\sum_e h_e N_e,\qquad
 \kappa=17/24-\sqrt2/2>0                                      \tag{6}
\]
for \(\delta\ge1/2\). This proves the value and forces zero disagreement at equality.

\subsection{Extracting the actual maximizing state}\label{proof7}

Write \(\eta=\sqrt{M-F}\). All errors \(O(\eta)\) below are in vector norm unless specified, with finite constants depending only on the fixed cycle and tilts. All operations use bounded operators of the displayed fixed norms, finite sums or inverses with explicit positive gaps.

For each edge put \(v_i=A_0^i\psi,v_j=A_0^j\psi,v=v_i+v_j=P\psi\). By (6),
\(\|(P_r-T_s)\psi\|^2=U_{rs}+V_{rs}\le C=O(\eta^2)\).
Thus \((I-Q)v,(I-T_s)v\) are \(O(\eta)\) since the corresponding projected vectors on \(\psi\) are close to \(v\). Complete each partial sign to a reflection by assigning its complement to plus. Continue to write \(Z,X\) for the completed Alice signs and use \(U,V\) for the two completed Bob signs. Denote the completed Bob projectors by \(\widehat B_{sb}\). Then
\[
\|\widehat R_{sb}\widehat B_{sb}v\|=O(\eta)
\]
with the same formula for the completed residual. Indeed \(B_{sb}(v-\psi)\) is small since \(B_{sb}\le T_s\) and \(P\) commutes with Bob. The added Bob outcome acts by \((I-T_s)v\), and the changes to Alice's signs are small on \(v\) and commute with Bob. Apply (6) and the triangle inequality. For reflections the inside identity of Section~\ref{proof6} is just a square, so with \(S=U+V,D=U-V\) (unnormalized here),
\[
\begin{gathered}
R=J-aZ-ZS-XD,\\ \langle v,Rv\rangle=J\sum_{s,b}\|\widehat R_{sb}\widehat B_{sb}v\|^2=O(\eta^2).
\end{gathered}
\]

The binary square identity used next is the tilted CHSH decomposition of Bamps and Pironio~\cite[Eq.~(26)]{bp}. Set
\[
\begin{gathered}
L=2Z-JS/2+(a/2)(ZS-XD),\\
 K=2X-JD/2+(a/2)(ZD-XS).
\end{gathered}
\]
Then \(L^2+K^2=2JR\). Indeed the terms from squaring the three groups contribute \(8+J^2+2a^2=2J^2\) by \(S^2+D^2=4\) and \(\{S,D\}=0\). Their mixed terms in order (first with second, first with third, second with third) give \(-2J(ZS+XD),0,-2JaZ\). Hence \(R\ge0\), \(Lv=O(\eta)\), and \(Rv=O(\eta)\) by \(R^2\le\|R\|R\). Now
\[
L-(a/2)R=(J/2-aZ)(JZ/2-S).
\]
With \(b=J/2>|a|\) this gives
\[
Sv=bZv+O(\eta),\qquad XDv=(b-aZ)v+O(\eta).               \tag{7}
\]

In particular \(Sv_i=bv_i+O(\eta)\), \(Sv_j=-bv_j+O(\eta)\), by the label projections. Write \(k=\sqrt{4-b^2}=\sqrt{b^2-a^2}>0\). From \(D^2=4-S^2\), \((D^2-k^2)v_i=O(\eta)\), and similarly at \(j\). By spectral calculus the reflection \(Y=\operatorname{sign}(D)\) (plus at zero) satisfies \((D-kY)v_i=O(\eta)\) since \(\big||x|-k\big|\le|x^2-k^2|/k\).
Apply \((b-S)/(2b)\) to the second relation of (7). Since \(SD=-DS\), the left side becomes \(XDv_i+O(\eta)\) and the right side \((b+a)v_j+O(\eta)\). Consequently
\[
(X\otimes Y)\frac{v_i}{\sqrt{z_i^*}}
       =\frac{v_j}{\sqrt{z_j^*}}+O(\eta),
\]
using \((b+a)/k=\sqrt{z_i^*/z_j^*}\) from the minimizing tilt. This also works in reverse by unitarity. Compose along fixed paths to vertex zero to obtain local unitaries \(U_i,V_i\) aligning each normalized-by-weight component to \(v_0/\sqrt{z_0^*}\) within \(O(\eta)\). Since \(\sum_i\|v_i\|^2=1\), the common reference vector has norm \(1+O(\eta)\) by the triangle inequality on the direct sum with weights \(\sqrt{z_i^*}\). For sufficiently small \(\eta\) normalize it to \(\xi\). This also proves \(p_i=z_i^*\) at equality.

To implement the alignment coherently Bob must read the labels too. Use just layer zero. For each edge let \(H_e^+\) be the spectral projection of its completed \(S\) onto \([0,\infty)\) and \(H_e^-=I-H_e^+\). By (7) the wrong sign has norm \(O(\eta)\) on each corresponding component since the spectral distance is at least \(b\). First use the original Bob edge projections \(T_{0,e}\), then the spectral sign for that edge. The operators \(M_i=H_e^+T_{0,e},M_j=H_e^-T_{0,e}\) satisfy \(\sum_i M_i^*M_i=I\) and \(M_i\psi=v_i+O(\eta)\) by \(T_{0,e}\psi=v_i+v_j+O(\eta)\). Local isometries with components \(U_i A_0^i\) and \(V_i M_i\), writing the index in local output registers, therefore produce
\(\sum_i\sqrt{z_i^*}|ii\rangle\otimes\xi+O(\eta)\).
Indeed projecting \(M_i\psi\) on any Alice label selects the matching component up to that error. For larger \(\eta\) increase the constant using the trivial distance bound 2. This proves the extraction assertion of Theorem~\ref{main5}.

\subsection{The entire tilted table}\label{proof8}

At zero deficit in (6), all equalities in (7) hold exactly. Each edge projection for any of the four questions of a layer selects the same vector \(v=v_i+v_j\) on \(\psi\). Each outcome projector inside that edge therefore acts on \(\psi\) as its completed binary projector on \(v\), with all mismatches absent. Write \(m=\|v\|^2,q=\|v_i\|^2-\|v_j\|^2\). The unnormalized expectations on \(v\) of
\[
Z, X, S, D, ZS, ZD, XS, XD
\]
are respectively
\[
q,0,bq,0,bm,0,0,bm-aq.
\]
Indeed \(D\) interchanges the Bob eigenspaces of \(S\) at \(b,-b\), and the local swap relation from Section~\ref{proof7} sends \(Xv_i\) into Alice label \(j\) and conversely. Thus \(X\) has zero diagonal expectation on either component and its cross expectations vanish by Bob orthogonality. The same reasoning with the sides exchanged applies to \(D\). The products follow from (7) and the same orthogonality. This determines the entire scored table by expanding the binary projectors, using \(U,V=(S\pm D)/2\).

For different layers let Alice use the layer input on edge \(e\) and Bob use an outcome on edge \(f\). The Bob block projection for \(f\) acts on every \(v_i\) by the indicator of membership in \(f\), by commuting through the common label projector. Bob also has mutually orthogonal projections separating \emph{all} components on the state. Indeed, within a single layer and edge, \(v_i,v_j\) are in both Bob block ranges, and \(Sv_i=bv_i,Sv_j=-bv_j\). Hence their Bob Schmidt supports lie in orthogonal eigenspaces, and supports for different edges lie in orthogonal block ranges. Projecting the Alice block equality on each such Bob support shows that Alice's layer block likewise acts on each \(v_i\) by its membership indicator. The joint projector thus kills all components outside \(e\cap f\), which has size at most one. For a common label \(i\), the joint probability is half the Bob outcome probability on \(v_i\) since the Alice difference maps to the other Alice label. The latter Bob probability is known from the common input. Thus even the four pairs of questions absent from the score have prescribed distributions. This proves uniqueness without requiring that all local measurements be simultaneously identifiable.

\section{A finite check and the formal statements}\label{sec:check}
One can test the rank argument without any operators. For a path on four labels, count the binary occupation vectors with a nontrivial cut. Each such cut separates adjacent counts.
\begin{verbatim}
from itertools import product
cuts = 0
for n in product(range(2), repeat=4):
    if len(set(n)) == 1:
        continue
    assert any(a != b for a, b in
               zip(n, n[1:]))
    cuts += 1
print(cuts)
\end{verbatim}
For example, take the rank-three cut with counts \((1,1,1,0)\) on labels \(0,1,2,3\). One layer contains \((0,1)\) and \((2,3)\). The other contains \((1,2)\). Only \((2,3)\) has unequal counts. Its contribution to the signed excess is twice its sign, so the absolute excess is two in the first layer and zero in the second. The loop counts \val{cuts}. The accompanying program \texttt{compute.py} also computes, for each of these vectors, the exact mean of the absolute excess over the signs in each layer, adds the two means, and checks that the sum is at least one. This finite calculation illustrates the cut estimate. The argument with arbitrary multiplicities above proves it.

The five numbered results are the five compared Lean statements in order. The formal model represents vectors by Hilbert--Schmidt maps from Bob's continuous dual to Alice's space, with the target split into label coordinates. The specialization by the spanning path and the recovery of a nonnegative tilt from the sine equation are written deductions. The fourth comparison checks the identity in the forward direction.
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Coladangelo\penalty5000{}CHSHNo\penalty5000{}Cross} ($360$ public declarations axiom-checked in the sealed snapshot, plus $59$ generated lemmas; $359$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 5/5 exact (automated check only). Witness module (Sanity.lean via ColadangeloCHSHNoCross/receipt.json): 5 of 5 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($38$ definitions ($9$ core + $29$ supporting), $5$ theorem signatures), $5$ of $5$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-1803-05904-a-generalization-of-the-chsh-in-synthesis}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}24-\allowbreak{}000075}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{main1}: Connectivity and robust extraction without penalties & Lean Kernel & \texttt{Coladangelo\allowbreak{}CHSHNo\allowbreak{}Cross.\allowbreak{}theorem1\_\allowbreak{}max\_\allowbreak{}and\_\allowbreak{}robust\_\allowbreak{}selftesting} \\
Theorem~\ref{main2}: Sharp dependence on dimension and score deficit & Lean Kernel & \texttt{Coladangelo\allowbreak{}CHSHNo\allowbreak{}Cross.\allowbreak{}theorem2\_\allowbreak{}optimal\_\allowbreak{}scaling\_\allowbreak{}rate} \\
Theorem~\ref{main3}: Distinct maximizing tables for the same state test & Lean Kernel & \texttt{Coladangelo\allowbreak{}CHSHNo\allowbreak{}Cross.\allowbreak{}theorem3\_\allowbreak{}maximizing\_\allowbreak{}correlation\_\allowbreak{}nonuniqueness} \\
Theorem~\ref{main4}: Common tilts and the alternating amplitude counterexample & Lean Kernel & \texttt{Coladangelo\allowbreak{}CHSHNo\allowbreak{}Cross.\allowbreak{}theorem4\_\allowbreak{}common\_\allowbreak{}tilt\_\allowbreak{}and\_\allowbreak{}alternating\_\allowbreak{}refutation} \\
Theorem~\ref{main5}: Optimal state and unique table for arbitrary cycle tilts & Lean Kernel & \texttt{Coladangelo\allowbreak{}CHSHNo\allowbreak{}Cross.\allowbreak{}theorem5\_\allowbreak{}arbitrary\_\allowbreak{}tilt\_\allowbreak{}robust\_\allowbreak{}selftesting\_\allowbreak{}and\_\allowbreak{}uniqueness} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Relation to earlier work}
Coladangelo, Goh and Scarani~\cite{cgs} give correlations certifying pure bipartite states. Coladangelo~\cite{col} asks for certification from a scalar score. The random signs above retain the binary reduction in that work even in the presence of disagreements. The spectral argument explains why the state is still determined.

For a compatible list the edge ratios telescope. In detail, the signed choice \(u_e=2t_e/\sqrt{2-t_e^2}\) gives \(b_e=t_e\), so the preferred ratio is \(c_j^2/c_i^2\). Thus \(z_i^*=c_i^2\). Taking the absolute value instead reverses every increasing step, which explains the distinction between the printed and signed tests.

Gowda~\cite{gowda} identifies the unsigned sign obstruction and gives a one-qubit violation for suitable targets at \(0\le\delta<(\sqrt{10}-3)/4\). Gowda's unsigned example exceeds the proposed bound. In the alternating example of Theorem~\ref{main4}, the actual maximum lies strictly below the proposed bound. There \(\Phi_d\) is a maximizing state, and \(\Phi_d\), with its equal coefficients, can be extracted from every maximizing strategy. The shared state itself can have unequal Schmidt coefficients, because the auxiliary factor is arbitrary. For compatible signed tilts Gowda's value bound applies at \(\delta\ge(2+\sqrt2)/4\), with uniqueness for strict inequality. On even cycles of length at least four our sufficient penalty is \(1/2\), including equality, and the optimizer can have value below two. We leave the smallest uniform sufficient penalty on these cycles undetermined.
\section{Data availability and use of AI}
The Lean sources are public at \url{https://github.com/mathdiscoveries/arxiv-1803-05904-a-generalization-of-the-chsh-in-synthesis}. The folder \texttt{paper} of that repository holds the exact finite check of Section~\ref{sec:check}. Run \texttt{python3 compute.py} in that folder. AI systems developed the argument, wrote and checked the formalization, and prepared the manuscript. No human mathematician has yet refereed the proof.


\begin{thebibliography}{9}
\bibitem{bp} C. Bamps and S. Pironio. Sum-of-squares decompositions for a family of Clauser-Horne-Shimony-Holt-like inequalities and their application to self-testing. \emph{Phys. Rev. A} 91, 052111 (2015). DOI: \href{https://doi.org/10.1103/PhysRevA.91.052111}{\nolinkurl{10.1103/PhysRevA.91.052111}}.
\bibitem{col} A. Coladangelo. Generalization of the Clauser-Horne-Shimony-Holt inequality self-testing maximally entangled states of any local dimension. \emph{Phys. Rev. A} 98, 052115 (2018). DOI: \href{https://doi.org/10.1103/PhysRevA.98.052115}{\nolinkurl{10.1103/PhysRevA.98.052115}}. Equation numbers refer to \href{https://arxiv.org/abs/1803.05904v2}{\nolinkurl{arXiv:1803.05904v2}}.
\bibitem{cgs} A. Coladangelo, K. T. Goh and V. Scarani. All pure bipartite entangled states can be self-tested. \emph{Nature Communications} 8, 15485 (2017). DOI: \href{https://doi.org/10.1038/ncomms15485}{\nolinkurl{10.1038/ncomms15485}}.
\bibitem{gowda} N. O. Gowda. Resolution of Coladangelo's Tilted Self-Testing Conjecture: A One-Qubit Refutation at Small Penalty and a Universal Proof for All Dimensions. Zenodo (2026). DOI: \href{https://doi.org/10.5281/zenodo.25168474}{\nolinkurl{10.5281/zenodo.25168474}}.
\end{thebibliography}
\end{document}